\documentclass[11pt]{article}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}
\crefname{theorem}{Theorem}{Theorems}
\crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{Definition}{Definitions}
\crefname{remark}{Remark}{Remarks}
\crefname{section}{Section}{Sections}
\setlist[enumerate]{leftmargin=*,itemsep=3pt,topsep=4pt}
\setlist[itemize]{leftmargin=*,itemsep=3pt,topsep=4pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\DeclareMathOperator{\Sz}{Sz}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Ent}{Ent}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Pp}{\mathbb P}
\newcommand{\Ee}{\mathbb E}
\newcommand{\one}{\mathbf 1}
\newcommand{\norm}[1]{\lVert#1\rVert}
\DeclarePairedDelimiterXPP{\opnorm}[1]{}{\lVert}{\rVert}{_{\mathrm{op}}}{#1}
\newcommand{\Step}[1]{\par\smallskip\noindent\textit{Step #1.}\ }
\DeclareMathOperator{\gap}{gap}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\PSL}{PSL}
\newcommand{\defeq}{\coloneqq}
\title{Expansion in powers of Suzuki groups}
\author{Alexander Lubotzky\thanks{Weizmann Institute of Science, Rehovot.
\texttt{alex.lubotzky@mail.huji.ac.il},
\texttt{yotam.shomroni@weizmann.ac.il}.}
\and
Yotam Shomroni\footnotemark[1]}
\date{\today}
\begin{document}
\maketitle

\begin{abstract}
In a companion paper, we proved that every $d$-generated direct power $G^m$
of a nonabelian finite simple group $G$, other than an alternating group or a
Suzuki group, has a symmetric generating multiset of at most $Cd$ elements
whose normalized spectral gap is at least $C^{-1}d^{-\log_23}$, for an
absolute constant $C$.  Here, in an AI-generated addendum to that paper, the
same is proved for the Suzuki groups $\Sz(q)$.
The main step is that, for $m\le q^{1/100}$ and with probability tending to
one as $q$ grows, a random pair of elements generates $\Sz(q)^m$ and gives a
Cayley graph whose spectral gap is bounded below independently of $q$ and
$m$.  For $m=1$ this is a theorem of Breuillard, Green and Tao.  The proof
follows the method of Bourgain and Gamburd, with a growth theorem for
$\Sz(q)^s$ whose constants do not depend on $s$.
\end{abstract}

\section{Introduction}

For a finite group $K$, a finite multiset in $K$ is \textbf{symmetric} if every
element and its inverse have the same multiplicity, and \textbf{generating} if
its support generates $K$.  The normalized spectral gap $\gap_K(S)$ of a
symmetric multiset $S$ in $K$ is defined in \cref{def:gap}.
In~\cite[Theorem~1.2]{LS}, we proved the analogue of the following theorem for every
nonabelian finite simple group other than the alternating groups and the
Suzuki groups.  Here we prove it for the Suzuki groups $\Sz(q)$, defined in
\cref{def:suzuki}.

\begin{theorem}[Main theorem]\label{thm:powers}
There is an absolute constant $C>0$ with the following property.  Let
$q=2^f$ with $f\ge3$ odd, let $G=\Sz(q)$, let $d\ge2$ and $m\ge1$, and
suppose that $G^m$ is generated by $d$ elements.  Then $G^m$ has a symmetric
generating multiset $S$ such that
\[
 |S|\le Cd,\qquad\gap_{G^m}(S)\ge C^{-1}d^{-\log_23}.
\]
\end{theorem}

For groups of Lie type of bounded rank, the proof in \cite{LS} uses a
theorem of Liebeck, Nikolov and Shalev~\cite{LNS}, by which such a group
over $\F_q$, other than $\Sz(q)$, is a product of a bounded number of
subgroups isomorphic to $\SL_2(\F_q)$ or $\PSL_2(\F_q)$.  The orders of
$\SL_2(\F_q)$ and $\PSL_2(\F_q)$ are divisible by $3$, while, by
\cite[Section 2.2(1)]{DJ}, the order of $\Sz(q)$ is $q^2(q^2+1)(q-1)$, which
is not, as $q\equiv2\pmod3$; hence $\Sz(q)$ has no such subgroups.  As in
\cite{LS}, we use the following consequence of the amplification theorem
\cite[Theorem~1.6]{LS}.

\begin{theorem}[{\cite[Corollary~3.9]{LS}}]\label{thm:amplification}
Let $G$ be a nonabelian finite simple group, let $\lambda\ge1$ be a real
number, and let $m_0\ge|G|^{1/\lambda}$ be an integer.  Suppose that $G^{m_0}$
has a symmetric generating multiset of size at most $k$ and gap at least
$\delta>0$.  Then every $d$-generated power $G^m$ has a symmetric generating
multiset $S$ with
\[
 |S|\le2\lambda k\,d,\qquad\gap_{G^m}(S)\ge\delta\,(2\lambda d)^{-\log_23}.
\]
\end{theorem}

Breuillard, Green and Tao~\cite[Theorem 1.2 and the first remark after it]{BGT}\footnote{We cite the numbering of the author's version of \cite{BGT}, linked in the bibliography.}
proved that, with probability tending to one as $q$ grows, a random pair of
elements of $\Sz(q)$ generates it, and the Cayley graphs so obtained form a
family of expanders.  Breuillard, Green, Guralnick and
Tao~\cite[Theorem~8.3]{BGGT} extended this to products of finite simple
groups of Lie type, with constants that depend on the rank of the product,
and hence, for $\Sz(q)^m$, on $m$.  We prove the following extension to
powers, with a spectral gap and with constants that do not depend on $m$.

\begin{theorem}\label{thm:main}
There are absolute constants $\varepsilon,C_1,q_*>0$ with the following
property.  Let $q=2^f\ge q_*$ with $f\ge3$ odd, let $1\le m\le q^{1/100}$,
choose $a,b\in\Sz(q)^m$ independently and uniformly, and let
\[
 \mu\defeq\tfrac14\bigl(\one_{\{a\}}+\one_{\{a^{-1}\}}
 +\one_{\{b\}}+\one_{\{b^{-1}\}}\bigr),
\]
a symmetric probability measure on $\Sz(q)^m$.  Then, with probability at
least $1-C_1q^{-1/10}$, the elements $a,a^{-1},b,b^{-1}$ are distinct, the set
$S=\{a,a^{-1},b,b^{-1}\}$ generates $\Sz(q)^m$, and $\mu$, the uniform measure
on $S$, has absolute spectral gap at least $\varepsilon$, defined in
\cref{def:gap}.
\end{theorem}

We deduce \cref{thm:powers} from \cref{thm:amplification,thm:main} at the end
of this section.  The proof of \cref{thm:main} has three parts.  In
\cref{prop:escape} we show that, for every nonempty set $I$ of coordinates,
after about $20|I|\log q$ steps the random walk on $\Sz(q)^I$ whose steps are
the projections of $a^{\pm1}$ and $b^{\pm1}$ is in a given proper subgroup $H$
with probability at most a fixed negative power of $[\Sz(q)^I:H]$.  This part
follows \cite[Theorem 2.3 and Section 4]{BGT}, with the word lengths kept as
variables, so that all $2^m-1$ nonempty sets of coordinates are handled at
once.  Following \cite[proof of Proposition~33]{LSG}, in \cref{sec:product}
we prove a growth theorem for $\Sz(q)^s$ whose constants do not depend on
$s$.  In \cref{sec:spectral}, following the method of Bourgain and
Gamburd~\cite{BG}, we show that the $\ell^2$ norm of $\mu^{(n)}$ becomes small
for $n$ of order $\log|\Sz(q)^m|$, and deduce the spectral gap from the lower
bound $c_{\rm rep}q^{3/2}$ of \cref{prop:suzuki}\ref{it:sz-dim} on the
dimensions of the nontrivial irreducible representations of $\Sz(q)$.

All logarithms are natural, and $[r]\defeq\{1,\ldots,r\}$ for $r\in\Z_{\ge1}$.
Each lower bound on $q$ below is absolute unless a dependence is stated.

Fix an odd integer $f\ge3$ and denote $q\defeq2^f$.  The automorphisms of $\F_q$
are the maps $\sigma_j\colon z\mapsto z^{2^j}$ with $0\le j<f$, and its
subfields are the fields $\F_{2^d}=\{z\in\F_q:z^{2^d}=z\}$, one for each
divisor $d$ of $f$.

\begin{definition}[Suzuki group; {\cite[Definition 3.1]{BGT}}]\label{def:suzuki}
Denote $\theta\defeq2^{(f+1)/2}$.  For $\alpha,\beta\in\F_q$ and
$\gamma\in\F_q\setminus\{0\}$, denote
\[
U(\alpha,\beta)\defeq\begin{pmatrix}
1&0&0&0\\
\alpha&1&0&0\\
\alpha^{\theta+1}+\beta&\alpha^\theta&1&0\\
\alpha^{\theta+2}+\alpha\beta+\beta^\theta&\beta&\alpha&1
\end{pmatrix},\qquad
\Omega\defeq\begin{pmatrix}0&0&0&1\\0&0&1&0\\0&1&0&0\\1&0&0&0\end{pmatrix},
\]
\[
D(\gamma)\defeq\diag(\gamma^{\theta+1},\gamma,\gamma^{-1},\gamma^{-\theta-1}),
\]
\[
Q\defeq\{U(\alpha,\beta):\alpha,\beta\in\F_q\},\qquad
B\defeq\{U(\alpha,\beta)D(\gamma):\alpha,\beta\in\F_q,\ \gamma\ne0\}.
\]
The \textbf{Suzuki group} is the group of matrices
\[
G=\Sz(q)\defeq B\ \cup\ \{U(\alpha,\beta)D(\gamma)\Omega U(\alpha',\beta'):
 \alpha,\beta,\alpha',\beta'\in\F_q,\ \gamma\ne0\}.
\]
\end{definition}
From now on $f,q,\theta,G,Q,B$ have the meanings just fixed.

For a group $K$ and a finite set $I$, the direct power $K^I$ has coordinates
indexed by $I$, and $K^r\defeq K^{[r]}$.  A subscript $I$ on an element of $K^{[m]}$,
or on a probability measure on $K^{[m]}$, denotes its projection to $K^I$.
For $E\subseteq K$, denote by $\langle E\rangle$ the subgroup generated by
$E$ and by $\one_E$ the indicator function of $E$, and denote
$E^j\defeq\{e_1\cdots e_j:e_i\in E\}$ and $E^{-1}\defeq\{e^{-1}:e\in E\}$.

For a probability measure $\mu$ on a finite group $K$ and $E\subseteq K$,
denote $\mu(E)\defeq\sum_{x\in E}\mu(x)$ and
$\supp\mu\defeq\{x:\mu(x)>0\}$; the measure $\mu$ is \textbf{symmetric} if
$\mu(x^{-1})=\mu(x)$ for every $x\in K$.  For probability measures $\mu$ and
$\nu$ on $K$, denote
\[
(\mu*\nu)(x)\defeq\sum_{y\in K}\mu(y)\nu(y^{-1}x),\qquad
\widetilde\mu(x)\defeq\mu(x^{-1}),
\]
let $\mu^{(n)}$ be the convolution of $n$ copies of $\mu$, with
$\mu^{(0)}=\one_{\{1\}}$, and let $u_A$ be the uniform measure on a nonempty
finite $A\subseteq K$.  The inner product on $\ell^2(K)$ is
$\langle v,w\rangle=\sum_xv(x)\overline{w(x)}$, with the norm
$\norm v_2=\langle v,v\rangle^{1/2}$, and $\ell^2_0(K)$ is the subspace of
functions with sum zero.  Denote by $\opnorm T$ the operator norm of a linear
map $T$, and by $\Pp$ and $\Ee$ probability and expectation.

\begin{definition}[Spectral gap]\label{def:gap}
Let $K$ be a finite group and let $\mu$ be a symmetric probability measure on
$K$.  Its \textbf{averaging operator} is
$M_\mu v(x)\defeq\sum_{y\in K}\mu(y)v(y^{-1}x)$, and $\mu$ has \textbf{\boldmath absolute
spectral gap at least $\varepsilon$} if
\[
\norm{M_\mu v}_2\le(1-\varepsilon)\norm v_2
\qquad\text{for every }v\in\ell^2_0(K).
\]
For a finite symmetric multiset $S$ in $K$, let $u_S$ be the uniform measure
on $S$, counted with multiplicity, and denote, as in
\cite[equation~(4)]{LS},
\begin{equation}\label{eq:gap}
 \gap_K(S)\defeq\inf_{0\ne v\in\ell^2_0(K)}
 \frac{\langle v-M_{u_S}v,v\rangle}{\norm v_2^2}.
\end{equation}
\end{definition}

\begin{proof}[Proof of \cref{thm:powers}]
Let $\varepsilon$, $C_1$ and $q_*$ be from \cref{thm:main}, and let
$q_2\ge\max(q_*,2^{200})$ satisfy $C_1q_2^{-1/10}<1$.  Let $q\ge q_2$, and
denote $G=\Sz(q)$ and $m_0\defeq\lfloor q^{1/100}\rfloor$.  By
\cref{thm:main}, there are $a,b\in G^{m_0}$ such that the set
$S_0=\{a,a^{-1},b,b^{-1}\}$ generates $G^{m_0}$ and $u_{S_0}$ has absolute
spectral gap at least $\varepsilon$.  Hence $\gap_{G^{m_0}}(S_0)\ge\varepsilon$,
because, by the Cauchy--Schwarz inequality, every $v\in\ell^2_0(G^{m_0})$
satisfies $\langle v-M_{u_{S_0}}v,v\rangle\ge\norm v_2^2
-\norm{M_{u_{S_0}}v}_2\norm v_2\ge\varepsilon\norm v_2^2$.  The group $G$ is
nonabelian simple and $|G|<q^5$ (see \cref{prop:suzuki}\ref{it:sz-simple}).
Hence, as $\lfloor x\rfloor\ge x/2$ for
$x\ge1$ and as $q^{1/200}\ge2$,
\[
m_0\ge\frac{q^{1/100}}2\ge q^{1/200}>|G|^{1/1000}>|G|^{1/1024}.
\]
By \cref{thm:amplification} with $\lambda=2^{10}$, $k=4$ and
$\delta=\varepsilon$, every $d$-generated power $G^m$ has a symmetric
generating multiset $S$ with $|S|\le2^{13}d$ and
$\gap_{G^m}(S)\ge\varepsilon\,(2^{11}d)^{-\log_23}=3^{-11}\varepsilon\,d^{-\log_23}$.
The groups $\Sz(q)$ with $q<q_2$ form a finite set, so, by
\cite[Corollary~6.1]{LS}, there is $C'>0$ such that, for each of them, every
$d$-generated power $G^m$ has a symmetric generating multiset $S$ with
$|S|\le C'd$ and $\gap_{G^m}(S)\ge C'^{-1}d^{-\log_23}$.  Therefore
\cref{thm:powers} holds with $C\defeq\max\{2^{13},3^{11}/\varepsilon,C'\}$.
\end{proof}

\subsection*{Acknowledgements and AI disclosure}
The authors were partially supported by the European Research Council (ERC)
under the European Union's Horizon 2020 research and innovation programme
(grant agreement No.~882751, TeStability).  This paper is an addendum to our
paper~\cite{LS}.  It is entirely AI-generated: it was written by OpenAI's
GPT-6 and then edited with Anthropic's Claude Opus, and we have not yet
verified it.

\section{Preliminaries}

\subsection{Walk inequalities}
\begin{lemma}\label{lem:cosets}
Let $K$ be a finite group, $\mu$ a symmetric probability measure,
$H\le K$, and $x\in K$.  For integers $n\ge n'\ge0$,
\[
\mu^{(2n)}(H)\le\mu^{(2n')}(H),\qquad
\mu^{(n')}(xH)^2\le\mu^{(2n')}(H).
\]
If a probability measure $\nu$ satisfies $\nu(xH)\le b_H$ for every
$x\in K$, then $(\xi*\nu)(xH)\le b_H$ for every probability measure
$\xi$ and every $x$.
Also $\norm\nu_2^2=(\widetilde\nu*\nu)(1)$ and
$\norm{\xi*\nu}_2\le\norm\nu_2$.
\end{lemma}
\begin{proof}
We repeat the short proofs of these estimates from
\cite[proof of Theorem 2.3, second paragraph of Section 4]{BGT} and
\cite[proofs of Lemma 15 and of Theorem 3]{Varju}.
Let $K/H$ be the set of left cosets of $H$.
On functions on $K/H$, let $P_gv(zH)=v(g^{-1}zH)$ and
$P=\sum_g\mu(g)P_g$.
Each $P_g$ preserves the $\ell^2$ norm, so $\opnorm P\le1$.
Its adjoint is $\sum_g\mu(g)P_{g^{-1}}=P$, by symmetry.
With $e_H=\one_{\{H\}}$, we have
\[
\mu^{(n')}(xH)=\langle P^{n'}e_H,e_{xH}\rangle,
\qquad \mu^{(2n')}(H)=\norm{P^{n'}e_H}_2^2.
\]
The first conclusion follows from $\opnorm P\le1$; the second follows
from the Cauchy--Schwarz inequality and $\norm{e_{xH}}_2=1$.
For convolution, sum first over the coset:
\[
(\xi*\nu)(xH)=\sum_g\xi(g)\nu(g^{-1}xH)
 \le\sum_g\xi(g)b_H=b_H.
\]
Moreover,
$(\widetilde\nu*\nu)(1)=\sum_g\nu(g^{-1})\nu(g^{-1})=\norm\nu_2^2$.
Finally, $\norm{\xi*\nu}_2\le\norm\nu_2$ is Young's inequality.
\end{proof}

\subsection{Words}
Let $F$ be the free group on $x,y$, let $|w|$ be the length of the reduced
word $w\in F$, and let $w(a,b)$ be the result of substituting a pair $a,b$ of
group elements for $x,y$.  Let $W_n$ be the product of $n$ independent uniform
choices from $x,x^{-1},y,y^{-1}$, reduced in $F$, so that $W_n(a,b)$ has law
$\mu^{(n)}$ for the pair $a,b$ and the measure $\mu$ of \cref{thm:main}, for
every $n\ge0$.  Denote $\rho\defeq\sqrt3/2$.

Denote $[g,h]\defeq g^{-1}h^{-1}gh$, and define words in $2^j$ variables by
$\psi_0(z)=z$ and
\[
\psi_{j+1}(z_1,\ldots,z_{2^{j+1}})
 =[\psi_j(z_1,\ldots,z_{2^j}),
   \psi_j(z_{2^j+1},\ldots,z_{2^{j+1}})].
\]
The derived series of a group $K$ is $K^{(0)}=K$ and
$K^{(j+1)}=\langle[g,h]:g,h\in K^{(j)}\rangle$, and $K$ has \textbf{derived
length at most $j$} if $K^{(j)}=\{1\}$.  By induction on $j$, every value of
$\psi_j$ on $K$ is in $K^{(j)}$.  In particular, $\psi_3$ takes the value $1$
on every eight elements of a group of derived length at most three.

\begin{proposition}\label{prop:free}
Let $F$ and $W_n$ be as above.
\begin{enumerate}[label=(\roman*),ref=(\roman*)]
\item\label{it:free-norm} By a theorem of Kesten~\cite[Theorem 3]{Kesten},
in the form \cite[Theorem 1.1(b)]{CV}, the averaging operator $M_F$ of the
uniform measure on $\{x,x^{-1},y,y^{-1}\}$ on $\ell^2(F)$ has
$\opnorm{M_F}=\rho$.
\item\label{it:free-count} By \cite[Lemma 4.1]{BGT}, there is an absolute
constant $C_0$ such that the following holds.  Let $t\ge1$, and let
$E\subseteq\{w\in F:|w|\le t\}$.  If $\psi_3(w_1,\ldots,w_8)=1$ for all
$w_1,\ldots,w_8\in E$, then $|E|\le C_0t^8$.
\end{enumerate}
\end{proposition}
Part \ref{it:free-count} weakens the exponent of the cited lemma to eight.
By the Cauchy--Schwarz inequality and \cref{prop:free}\ref{it:free-norm},
for every $w\in F$ and $n\ge0$,
\begin{equation}\label{eq:free-atom}
\Pp(W_n=w)=\langle M_F^n\one_{\{1\}},\one_{\{w\}}\rangle
 \le\opnorm{M_F}^n\norm{\one_{\{1\}}}_2\norm{\one_{\{w\}}}_2
 =\rho^n.
\end{equation}

\subsection{Inputs on the Suzuki groups}
\begin{proposition}\label{prop:suzuki}
Let $G=\Sz(q)$ be as in \cref{def:suzuki}.
\begin{enumerate}[label=(\roman*),ref=(\roman*)]
\item\label{it:sz-simple} By \cite[Section 2.2(1)]{DJ}, the group $G$ is
simple, of order $|G|=q^2(q^2+1)(q-1)$, and, by \cite[Section 2.1]{DJ},
$|B|=q^2(q-1)$.  Hence $q^4<|G|<q^5$, as
$(q^2+1)(q-1)=q^3-q^2+q-1$, and $G$ is nonabelian, because its order is not
prime.  By \cite[Definition 3.1 and the paragraph after it]{BGT}, the
parameterizations in \cref{def:suzuki} are one-to-one.  Every element of $G$
has determinant one, because $\det U(\alpha,\beta)=\det\Omega=1$ and
$\det D(\gamma)=\gamma^{\theta+1}\gamma\gamma^{-1}\gamma^{-\theta-1}=1$.
\item\label{it:sz-subgroups} By \cite[Lemma 3.2]{BGT}, every proper subgroup
of $G$ is either solvable of derived length at most three or conjugate to
$\Sz(2^d)$ for a proper divisor $d$ of $f$; here $d\ge3$, because, by
\cite[Section 2.3.3]{DJ}, $\Sz(2)\cong\mathrm{AGL}_1(5)$, which is solvable
of derived length two.
\item\label{it:sz-words} By \cite[Lemma 3.4]{BGT}, there is an absolute
$c_0>0$ such that every nontrivial $w\in F$ with $|w|<c_0\sqrt q$ has
$w(a,b)\ne1$ for some $a,b\in G\setminus B$.
\item\label{it:sz-dim} By \cite[Theorem 2.2]{BGT}, there is an absolute
$c_{\rm rep}>0$ such that every nontrivial irreducible complex
representation $\pi$ of $G$ has $\dim\pi\ge c_{\rm rep}q^{3/2}$.
\item\label{it:sz-growth} By \cite[Theorem 77]{PS}, applied to the Suzuki
groups, there is an absolute $\varepsilon_0>0$ such that every generating set
$A\subseteq G$ satisfies either $A^3=G$ or $|A^3|\ge |A|^{1+\varepsilon_0}$.
\item\label{it:sz-aut} By \cite[Section 2.2(2)]{DJ}, every automorphism of
$G$ has the form $g\mapsto x\sigma_j(g)x^{-1}$ for some $x\in G$ and some
$0\le j<f$, where $\sigma_j$ acts on matrix entries.
\end{enumerate}
\end{proposition}
In part \ref{it:sz-words} the hypothesis that $w$ be nontrivial is ours: the
cited lemma omits it, although its proof uses it.
For $g\in G$, denote by $p_g(X)\defeq\det(XI_4-g)$ its characteristic
polynomial, where $I_4$ is the identity matrix.  Its constant term is
$\det g=1$, by \cref{prop:suzuki}\ref{it:sz-simple}, so
\[
p_g(X)=X^4+c_1(g)X^3+c_2(g)X^2+c_3(g)X+1
\qquad\text{for some }c_1(g),c_2(g),c_3(g)\in\F_q.
\]
For a subfield $\F_{2^d}\le\F_q$, the notation $p_g\in\F_{2^d}[X]$ means that
$c_1(g),c_2(g),c_3(g)\in\F_{2^d}$.

\begin{proposition}[{\cite[Lemmas 4.2--4.3]{BGT}}]
\label{prop:polynomials}
Let $q,\theta,G$ be as in \cref{def:suzuki}, with $f\ge5$.
\begin{enumerate}[label=(\roman*),ref=(\roman*)]
\item\label{it:poly-zeros} Let $P$ be a polynomial in $2k$ variables over $\F_q$, of degree
at most $e$ in each variable.  If the function
$P(z_1,\ldots,z_k,z_1^\theta,\ldots,z_k^\theta)$ is not identically zero
on $\F_q^k$, then its zero set has at most $C_2keq^{k-1/2}$ elements,
where $C_2$ is absolute.
\item\label{it:poly-coeff} Let $w\in F$ have length $L\ge1$, let
$j\in\{1,2,3\}$, and let $z\in\F_q\setminus\{0\}$.  For independent uniform
$a,b\in G$, the probability that $c_j(w(a,b))=z$ is at most
$C_3Lq^{-1/2}$, where $C_3$ is absolute.
\item\label{it:poly-order} By \cite[proof of Theorem 2.3, the paragraph
after Corollary 4.4]{BGT}, if $g\in G$ has $c_1(g)=c_2(g)=c_3(g)=0$, then
$g^4=1$.
\end{enumerate}
\end{proposition}

\section{Simultaneous subgroup escape}\label{sec:escape}
For a polynomial $p$ over $\F_q$, let $\sigma_j(p)$ be the polynomial obtained
by applying $\sigma_j$ to each coefficient of $p$.  Denote
\[
\begin{split}
\mathcal A&\defeq\{g\in G:p_g\in\F_{2^d}[X]
                 \text{ for some proper divisor }d\text{ of }f\},\\
\mathcal D&\defeq\{(g,h)\in G^2:p_h=\sigma_j(p_g)
                 \text{ for some }0\le j<f\}.
\end{split}
\]

\begin{lemma}\label{lem:word}
There is an absolute $C_4$ with the following property.  Let $f\ge5$, and
let $1\ne w\in F$ have length $L<c_0\sqrt q/4$, where $c_0$ is from
\cref{prop:suzuki}\ref{it:sz-words}. Let $(a,b)$ and $(a',b')$ be independent
uniform pairs in $G^2$. Then
\[
\begin{split}
\Pp(w(a,b)=1)&\le C_4Lq^{-1/2},\\
\sup_{p\in\F_q[X]}\Pp(p_{w(a,b)}=p)&\le C_4Lq^{-1/2},\\
\Pp(w(a,b)\in\mathcal A)&\le C_4Lq^{-1/6},\\
\Pp((w(a,b),w(a',b'))\in\mathcal D)&\le C_4fLq^{-1/2}.
\end{split}
\]
\end{lemma}
\begin{proof}
We follow \cite[the proof of Lemma 3.5 in Appendix B]{BGT} and
\cite[the proofs of Corollary 4.4 and of equation (4.7)]{BGT}, keeping the
length $L$ as a variable.

\Step{1. Relations}
The probability that $a$ or $b$ belongs to $B$ is at most
$2|B|/|G|=2/(q^2+1)$, so it is enough to bound the probability of
$w(a,b)=1$ on the event $a,b\in G\setminus B$ and then to add
$2/(q^2+1)$.

Write $a=U(\alpha_1,\beta_1)D(\gamma_1)\Omega U(\alpha_1',\beta_1')$ and
$b=U(\alpha_2,\beta_2)D(\gamma_2)\Omega U(\alpha_2',\beta_2')$, so that the
pair is determined by ten parameters $z_1,\ldots,z_{10}\in\F_q$, five for each
of $a$ and $b$, of which $\gamma_1$ and $\gamma_2$ must be nonzero.  We shall
apply \cref{prop:polynomials}\ref{it:poly-zeros} with $k=10$, its $2k$
variables being $z_1,\ldots,z_{10}$ and $z_1^\theta,\ldots,z_{10}^\theta$.

Each entry of $U(\alpha,\beta)$ is a polynomial of degree at most two in each
of $\alpha,\beta,\alpha^\theta,\beta^\theta$, and $\Omega$ is constant, while
$D(\gamma)$ contributes only the two variables $\gamma,\gamma^\theta$, with
exponents between $-1$ and $1$.  Each parameter occurs in exactly one factor
of $UD\Omega U'$, so every entry of a positive letter has degree at most two
in each variable, with diagonal exponents between $-1$ and $1$.  A negative
letter is the inverse of such a matrix, of determinant one, so each of its
entries is a three-by-three minor of it: degree at most six, with diagonal
exponents between $-3$ and $3$.  Multiplying $L$ letters adds degrees, so
every entry of $w(a,b)$ has degree at most $6L$ in each variable, with
diagonal exponents between $-3L$ and $3L$.

The sixteen equations $w(a,b)_{ij}=(I_4)_{ij}$ therefore become polynomial
equations after multiplication by
$(\gamma_1\gamma_1^\theta\gamma_2\gamma_2^\theta)^{3L}$, of degree at most
$e=6L$ in each variable.  By \cref{prop:suzuki}\ref{it:sz-words}, at least one
of the sixteen is not identically zero on $(G\setminus B)^2$, hence not
identically zero as a function of the ten variables.  By
\cref{prop:polynomials}\ref{it:poly-zeros}, its zero set has at most
$C_2\cdot10\cdot6L\,q^{10-1/2}$ elements, out of $q^{10}$ tuples, so its
probability under unrestricted parameters is at most $60C_2Lq^{-1/2}$.
Conditioning $\gamma_1,\gamma_2$ to be nonzero multiplies this by
$(1-1/q)^{-2}\le2$, and adding $2/(q^2+1)$ gives a bound $C_5Lq^{-1/2}$ with
$C_5$ absolute.
This argument needs only $L<c_0\sqrt q$.

\Step{2. A fixed characteristic polynomial}
Every $p_g$ is monic of degree four with constant term one, so
$\Pp(p_{w(a,b)}=p)=0$ for every other $p$.  If $p$ is of that form and has a
nonzero coefficient of $X$, $X^2$ or $X^3$, then, by
\cref{prop:polynomials}\ref{it:poly-coeff} applied to that coefficient,
$\Pp(p_{w(a,b)}=p)\le C_3Lq^{-1/2}$.  The one $p$ left is $X^4+1$, and then,
by \cref{prop:polynomials}\ref{it:poly-order}, $w(a,b)^4=1$.
The word $w^4$ is nontrivial, as $F$ is torsion-free, and
$|w^4|\le4L<c_0\sqrt q$, so Step 1 applies to $w^4$.
The second estimate holds with $C_6=\max(C_3,4C_5)$.

\Step{3. Proper subfields}
Every proper divisor of the odd integer $f$ is at most $f/3$.
Thus the union of the proper subfields has size at most
\[
\sum_{d=1}^{\lfloor f/3\rfloor}2^d
 =2^{\lfloor f/3\rfloor+1}-2<2q^{1/3}.
\]
If $p_{w(a,b)}$ is defined over a proper subfield, then either an
intermediate coefficient is nonzero and belongs to this union, or
all three coefficients vanish.  Hence, by a union bound,
\cref{prop:polynomials}\ref{it:poly-coeff} and Step 2,
\[
\Pp(w(a,b)\in\mathcal A)\le3(2q^{1/3})C_3Lq^{-1/2}+C_6Lq^{-1/2}
 \le(6C_3+C_6)Lq^{-1/6}.
\]

\Step{4. A pair of characteristic polynomials}
Condition on $(a,b)$. There are at most $f$ polynomials
$\sigma_j(p_{w(a,b)})$, and, by Step 2, $p_{w(a',b')}$ equals each of them
with probability at most $C_6Lq^{-1/2}$.  Hence
$\Pp((w(a,b),w(a',b'))\in\mathcal D)\le fC_6Lq^{-1/2}$.  Take $C_4$ to be the
maximum of the four absolute constants just obtained.
\end{proof}

\begin{lemma}\label{lem:simultaneous}
Let $1\le m\le q^{1/100}$, choose $a,b\in G^m$ independently and
uniformly, and denote
$\mu\defeq\tfrac14\bigl(\one_{\{a\}}+\one_{\{a^{-1}\}}+\one_{\{b\}}+\one_{\{b^{-1}\}}\bigr)$,
as in \cref{thm:main}.  For $r\ge1$, denote
\[
n_r\defeq2\lceil10r\log q\rceil,\qquad
g_r\defeq\lfloor(r/10)\log q\rfloor,
\]
so that $n_r\le20r\log q+2\le21r\log q$ once $r\log q\ge2$, which holds for
$q\ge8$.
For all sufficiently large $q$, with probability at least
$1-C_7q^{-1/10}$, the following hold at once.
\begin{enumerate}[label=(\roman*),ref=(\roman*)]
\item\label{it:sim-relations} If $I\subseteq[m]$ has size $r$, no nontrivial word of length
at most $g_r$ equals $1$ at $(a_I,b_I)$.
\item\label{it:sim-subfield} If $I\subseteq[m]$ has size $r$, then
$\mu_I^{(n_r)}(\mathcal A^I)\le q^{-r/100}$, where $\mathcal A^I$ is the set
of elements of $G^I$ all of whose coordinates are in $\mathcal A$.
\item\label{it:sim-pairs} A matching is a set of pairs $(i,j)$ with $i<j$, in which no
coordinate occurs in two pairs.
For a matching $M$, denote
\[
E_M\defeq\{z\in G^m:(z_i,z_j)\in\mathcal D\text{ for every }(i,j)\in M\}.
\]
If $M$ has $r$ pairs, then $\mu^{(n_r)}(E_M)\le q^{-r/100}$.
\end{enumerate}
The constant $C_7$ is absolute.
\end{lemma}
\begin{proof}
We follow the word-counting and averaging argument of
\cite[the proof of Lemma 3.5 in Appendix B, and the proof of Theorem 2.3]{BGT},
applied to independent sets of coordinates.

\Step{1. Uniform bounds for all words used}
For large $q$ we have $n_m\le21m\log q\le21q^{1/100}\log q<c_0\sqrt q/4$.
Therefore, by \cref{lem:word}, for every nontrivial word $w$ of length at
most $n_m$, and for all $i\ne j$ in $[m]$, as $(a_i,b_i)$ and $(a_j,b_j)$ are
independent uniform pairs in $G^2$, we have
\begin{equation}\label{eq:weak-word}
\begin{split}
\Pp(w(a_i,b_i)=1)&\le q^{-1/3},\\
\Pp(w(a_i,b_i)\in\mathcal A)&\le q^{-1/7},\\
\Pp((w(a_i,b_i),w(a_j,b_j))\in\mathcal D)&\le q^{-1/3}
\end{split}
\end{equation}
for all large $q$.  Indeed, $L\le n_m\le21q^{1/100}\log q$, so, by
\cref{lem:word}, the middle probability is at most
$21C_4q^{1/100}\log q\cdot q^{-1/6}$, which is at most $q^{-1/7}$ as soon as
\[
 21C_4\log q\le q^{1/6-1/100-1/7}=q^{29/2100}.
\]
In the same way, the first probability is at most
$21C_4q^{1/100}\log q\cdot q^{-1/2}$ and the third is at most that times
$f=(\log q)/\log2$, and both are at most $q^{-1/3}$ as soon as
\[
 \frac{21C_4(\log q)^2}{\log2}\le q^{1/2-1/100-1/3}=q^{47/300}.
\]

\Step{2. Relations on subsets}
There are $4\cdot3^{j-1}$ reduced words of length $j\ge1$:
the first letter has four choices, and each later letter has three.
Thus there are $2(3^{g_r}-1)<2\cdot3^{g_r}$ nontrivial words of
length at most $g_r$.  For a fixed such word and a fixed $r$-element set
$I$, by the first inequality of \eqref{eq:weak-word} and the independence of
the coordinates, the probability of a relation at every coordinate in $I$ is
at most $q^{-r/3}$.
There are at most $m^r\le q^{r/100}$ such sets, and $3^{g_r}\le
q^{r(\log3)/10}$.  Hence the probability that \ref{it:sim-relations} fails is
at most
\[
2\sum_{r=1}^m q^{-r(1/3-1/100-(\log3)/10)}.
\]

\Step{3. Arithmetic constraints}
As $n_r\ge20r\log q$ and $20\log(1/\rho)=10\log(4/3)>1/3$, by
\eqref{eq:free-atom} we have $\Pp(W_{n_r}=1)\le\rho^{n_r}\le q^{-r/3}$.
For a fixed nontrivial reduced word $w$ of length at most $n_r$, by the
second inequality of
\eqref{eq:weak-word} and the independence of the coordinates,
$\Pp(w(a_I,b_I)\in\mathcal A^I)\le q^{-r/7}$.  Hence
\[
\Ee_{a,b}\,\mu_I^{(n_r)}(\mathcal A^I)
 =\sum_w\Pp(W_{n_r}=w)\,\Pp(w(a_I,b_I)\in\mathcal A^I)
 \le q^{-r/3}+q^{-r/7}\le2q^{-r/7}.
\]
By Markov's inequality, $\mu_I^{(n_r)}(\mathcal A^I)>q^{-r/100}$ with
probability at most $2q^{-r/7+r/100}$.  Summing over the at most
$m^r\le q^{r/100}$ sets $I$ of size $r$, and over $r$, the probability that
\ref{it:sim-subfield} fails is at most
$2\sum_{r=1}^m q^{-r(1/7-2/100)}$.

\Step{4. Paired constraints}
For a fixed matching of size $r$, its pairs use disjoint random
coordinates, so, for a fixed nontrivial word of length at most $n_r$, by the
third inequality of
\eqref{eq:weak-word} and independence, the probability that every pair satisfies its constraint is at
most $q^{-r/3}$.  The trivial word has probability $\Pp(W_{n_r}=1)\le
q^{-r/3}$.  Hence, as in Step 3, by Markov's inequality and a sum over the at
most $m^{2r}\le q^{2r/100}$ matchings, the probability that
\ref{it:sim-pairs} fails is at most
$2\sum_{r=1}^{\lfloor m/2\rfloor}q^{-r(1/3-3/100)}$.

The exponents $1/3-1/100-(\log3)/10$, $1/7-2/100$ and $1/3-3/100$ of the
three series are greater than $1/10$, and $\sum_{r\ge1}x^r\le2x$ for
$0\le x\le1/2$, so, for $q\ge2^{10}$, each of the three failure probabilities
is at most $4q^{-1/10}$, and $C_7=12$ works.
\end{proof}

\begin{lemma}\label{lem:solvable}
There is an absolute $d_0$ with $0<d_0<1/100$ with the following property.
Assume $q$ is sufficiently large, let $(a,b)$ satisfy
\cref{lem:simultaneous}\ref{it:sim-relations}, and let $I\subseteq[m]$ have
size $r\ge1$.  Then $\mu_I^{(n)}(H)\le q^{-d_0r}$ for every subgroup
$H\le G^I$ of derived length at most three and every even $n\ge n_r$.
\end{lemma}
\begin{proof}
We follow \cite[proof of Theorem 2.3, Section 4, algebraic case]{BGT}.
Denote $t_r\defeq2\lfloor g_r/128\rfloor$.
If $r\log q\ge2580$, then, by the definitions of the floors,
\[
\frac{r\log q}{1280}\le t_r\le\frac{r\log q}{640},
\qquad64t_r\le g_r.
\]
For the lower bound, $t_r\ge(r\log q)/640-2-1/64$, which is at least
$(r\log q)/1280$ as $r\log q\ge2580$.
Let $E=\{w\in F:|w|\le t_r,\ w(a_I,b_I)\in H\}$.
The word $\psi_3(w_1,\ldots,w_8)$ has length at most $4^3t_r=64t_r$,
and it evaluates to $1$ whenever $w_1,\ldots,w_8\in E$.
By \cref{lem:simultaneous}\ref{it:sim-relations}, it is therefore the trivial
free word.  Every $w$ with $W_{t_r}=w$ and $w(a_I,b_I)\in H$ is in $E$, so,
by \eqref{eq:free-atom} and \cref{prop:free}\ref{it:free-count},
\[
\mu_I^{(t_r)}(H)\le|E|\rho^{t_r}\le C_0t_r^8\rho^{t_r}.
\]
Choose a fixed $t_0$ so that $C_0t^8\le\rho^{-t/2}$ for all
$t\ge t_0$. This is possible because
$\log C_0+8\log t\le (t/2)\log(1/\rho)$ for all large $t$.
If $\log q\ge\max(2580,1280t_0)$, then
\[
\mu_I^{(t_r)}(H)\le\rho^{t_r/2}
 \le q^{-r\log(1/\rho)/2560}.
\]
Take $d_0=\log(1/\rho)/2560$.  Both $t_r$ and $n$ are even and
$n\ge n_r\ge t_r$, so, by \cref{lem:cosets},
$\mu_I^{(n)}(H)\le\mu_I^{(t_r)}(H)\le q^{-d_0r}$.
\end{proof}

A subgroup of a direct product is \textbf{subdirect} if its projection to each
factor is onto.

\begin{proposition}[Scott's lemma; {\cite[Lemma 2.3(1) and
Definition 2.2]{DS}}]\label{prop:scott}
Let $K$ be a nonabelian simple group and let $P\le K^{[t]}$ be subdirect, with
$t\ge1$.  There are a partition of $[t]$ into nonempty sets $I_1,\ldots,I_k$
and automorphisms $\alpha_1,\ldots,\alpha_t$ of $K$ such that, denoting by
$j(i)$ the index with $i\in I_{j(i)}$,
\[
P=\{(\alpha_i(z_{j(i)}))_{i\in[t]}: z_1,\ldots,z_k\in K\}.
\]
In particular, $|P|=|K|^k$.
\end{proposition}

\begin{proposition}\label{prop:escape}
There is an absolute $\eta>0$ with the following property.  Assume $q$ is
sufficiently large, and let $(a,b)$ satisfy all three parts of
\cref{lem:simultaneous}.  Then, for every $I\subseteq[m]$ of size $s\ge1$
and every proper subgroup $H<G^I$,
\[
\mu_I^{(n_s)}(H)\le[G^I:H]^{-\eta},\qquad
\mu_I^{(n_s)}(xH)\le[G^I:H]^{-\eta/2}\quad\text{for every }x\in G^I.
\]
Moreover, $a_I$ and $b_I$ generate $G^I$.
\end{proposition}
\begin{proof}
\Step{1. Count the constraints on $H$}
Split $I$ into three sets: $I_{\rm sol}$, the coordinates at which the
projection of $H$ is proper and solvable; $I_{\rm sub}$, those at which it is
proper and not solvable; and $I_{\rm full}$, those at which it is $G$.
Denote their sizes by $u,v,t$, so that $u+v+t=s$.  By
\cref{prop:suzuki}\ref{it:sz-subgroups}, each projection at a coordinate in
$I_{\rm sol}$ has derived length at most three, and each projection at a
coordinate in $I_{\rm sub}$ is a conjugate of a subfield group $\Sz(2^d)$
for a proper divisor $d$ of $f$.
For $t>0$, apply \cref{prop:scott} to the projection of $H$ to
$G^{I_{\rm full}}$, which is subdirect, and let $k$ be its number of blocks.
In a block of size $\ell$, choose $\lfloor\ell/2\rfloor$ disjoint pairs.
Since $\lfloor\ell/2\rfloor\ge(\ell-1)/2$, the resulting matching $M$ has
size $e\ge(t-k)/2$.
If $t=0$, set $k=e=0$.
\Step{2. Bound the walk on each type of constraint}
If $u>0$, denote by $H_i$ the projection of $H$ to the coordinate $i$.  The
product $\prod_{i\in I_{\rm sol}}H_i$ has derived length at most three, since
commutators are computed coordinatewise, and it contains the projection of
$H$ to $G^{I_{\rm sol}}$.  Hence, by \cref{lem:solvable} with $r=u$ and
$n=n_s$, which is even and at least $n_u$,
\[
\mu_I^{(n_s)}(H)\le\mu_{I_{\rm sol}}^{(n_s)}\Bigl(\prod_{i\in I_{\rm sol}}H_i\Bigr)
 \le q^{-d_0u}.
\]

If $v>0$, let $\Gamma$ be the product of the $v$ conjugate subfield groups,
a subgroup of $G^{I_{\rm sub}}$.  It is contained in
$\mathcal A^{I_{\rm sub}}$: the entries of an element $g$ of $\Sz(2^d)$ are in
$\F_{2^d}$, so $p_g\in\F_{2^d}[X]$, and conjugation does not change the
characteristic polynomial.  By
\cref{lem:simultaneous}\ref{it:sim-subfield},
$\mu_{I_{\rm sub}}^{(n_v)}(\Gamma)\le q^{-v/100}$, and, by \cref{lem:cosets},
as $\Gamma$ is a subgroup, the same bound holds for
$\mu_{I_{\rm sub}}^{(n_s)}(\Gamma)$.  The projection of $H$ to
$G^{I_{\rm sub}}$ is contained in $\Gamma$, so
$\mu_I^{(n_s)}(H)\le\mu_{I_{\rm sub}}^{(n_s)}(\Gamma)\le q^{-v/100}$.

If $e>0$, then, by \cref{prop:scott}, for every pair $(i,i')\in M$, every
$z\in H$ satisfies $z_{i'}=\alpha_{ii'}(z_i)$, where
$\alpha_{ii'}\defeq\alpha_{i'}\alpha_i^{-1}\in\Aut(G)$.
By \cref{prop:suzuki}\ref{it:sz-aut}, there are $\kappa\in G$ and $0\le j<f$
with $\alpha_{ii'}(g)=\kappa\sigma_j(g)\kappa^{-1}$ for every $g\in G$, so
$p_{\alpha_{ii'}(g)}=p_{\sigma_j(g)}$, as conjugation does not change the
characteristic polynomial.  The determinant is a polynomial in the matrix
entries with coefficients in the prime field, so $\sigma_j$ commutes with it,
and $p_{\sigma_j(g)}=\sigma_j(p_g)$.  Hence
$\Gamma_M\defeq\{z\in G^I:z_{i'}=\alpha_{ii'}(z_i)\text{ for every }(i,i')\in M\}$
is a subgroup of $G^I$ containing $H$, and its preimage in $G^m$ is
contained in the set $E_M$ of
\cref{lem:simultaneous}\ref{it:sim-pairs}.  Therefore
$\mu_I^{(n_e)}(\Gamma_M)\le\mu^{(n_e)}(E_M)\le q^{-e/100}$, and, by
\cref{lem:cosets}, as $\Gamma_M$ is a subgroup,
\[
\mu_I^{(n_s)}(H)\le\mu_I^{(n_s)}(\Gamma_M)\le\mu_I^{(n_e)}(\Gamma_M)
 \le q^{-e/100}.
\]
Since $d_0<1/100$, these three bounds imply
\[
\mu_I^{(n_s)}(H)\le q^{-d_0\max(u,v,e)}.
\]

\Step{3. Compare the constraint count with the index}
The projection of $H$ to $G^{I_{\rm full}}$ has order $|G|^k$, so
$|H|\ge |G|^k$.  Also
\[
s-k=u+v+t-k\le u+v+2e\le4\max(u,v,e).
\]
By \cref{prop:suzuki}\ref{it:sz-simple}, $|G|<q^5$; consequently,
\[
[G^I:H]\le |G|^{s-k}\le q^{20\max(u,v,e)},
\qquad
q^{-d_0\max(u,v,e)}\le[G^I:H]^{-d_0/20}.
\]
Take $\eta=d_0/20$.  By \cref{lem:cosets},
\[
\mu_I^{(n_s)}(xH)^2\le\mu_I^{(2n_s)}(H)
 \le\mu_I^{(n_s)}(H)\le[G^I:H]^{-\eta}.
\]
This proves the coset bound.
If $a_I,b_I$ generated a proper subgroup $H<G^I$, then
$\mu_I^{(n_s)}(H)=1$, whereas, by the first bound,
$\mu_I^{(n_s)}(H)<1$, since $[G^I:H]>1$.  Hence
$\langle a_I,b_I\rangle=G^I$.
\end{proof}

\section{Growth in a direct power}\label{sec:product}
In the growth theorem we need, \cref{thm:product} below, all direct
factors are equal.  Its proof follows the scheme of
\cite[proof of Proposition 33]{LSG}; we cannot apply that proposition
itself, because its hypotheses include that the factors be pairwise
nonisomorphic.

\subsection{Subgroups and representations}
For a group $K$, denote by $Z(K)$ its centre, by $C_K(x)$ the centralizer of
$x\in K$, and by $N_K(H)$ the normalizer of $H\le K$.

Denote $L_0\defeq16$.  By \cref{prop:suzuki}\ref{it:sz-dim}, for all sufficiently
large $q$,
\begin{equation}\label{eq:dim-bound}
\dim\pi>|G|^{1/L_0}
\qquad\text{for every nontrivial irreducible representation $\pi$ of $G$}.
\end{equation}
Indeed, by \cref{prop:suzuki}\ref{it:sz-simple}, $|G|<q^5$, and
$c_{\rm rep}q^{3/2}>q^{5/16}$ for all large $q$.  Consequently,
\begin{equation}\label{eq:minimum-index}
[G:H]>|G|^{1/L_0}\qquad\text{for every }H<G.
\end{equation}
Indeed, $G$ acts on the functions with sum zero on $G/H$, a nonzero space of
dimension $[G:H]-1$ with no nonzero invariant vector, as the action is
transitive; so, by \eqref{eq:dim-bound}, $[G:H]-1>|G|^{1/L_0}$.

Denote $A_0\defeq\{D(\gamma):\gamma\in\F_q\setminus\{0\}\}$ (in
\cite[Section 2.1]{DJ}, $D(\gamma)$ is denoted $a_{\gamma^\theta}$).  As
$D(\gamma)D(\gamma')=D(\gamma\gamma')$, the group $A_0$ is cyclic of order
$q-1$; also $B=QA_0$ and $Q\cap A_0=\{1\}$, by \cref{def:suzuki}.

\begin{proposition}\label{prop:structure}
Let $G=\Sz(q)$, with $Q,B$ from \cref{def:suzuki}, and let $\mathcal T$ be the
set of those cyclic subgroups of odd order of $G$ that are not contained in
any larger one; we call them \textbf{tori}.
\begin{enumerate}[label=(\roman*),ref=(\roman*)]
\item\label{it:str-meet} By \cite[Section 2.1]{DJ}, $Q$ is a group of order
$q^2$.  By \cite[Section 2.2(3)]{DJ}, distinct conjugates of $Q$ intersect in
$\{1\}$, and the intersection of two distinct conjugates of $B$ is a
conjugate of $A_0$.  By \cite[Section 2.2(4)]{DJ}, every element of $Q$ has
fourth power $1$, and each element of order two in $Q$ is in $Z(Q)$.  By
\cite[Section 2.2(7)]{DJ}, distinct members of $\mathcal T$ intersect in
$\{1\}$, and every nonidentity element of $G$ either is in a conjugate of $Q$
or has odd order.
\item\label{it:str-normalizers} By \cite[Section 2.2(5)]{DJ}, the group $A_0$
acts regularly by conjugation on the nonidentity elements of $Z(Q)$; in
particular, conjugation by a nonidentity element of $A_0$ fixes none of them.  By
\cite[Section 3.4.2]{DJ}, every nontrivial subgroup of $A_0$ has centralizer
$A_0$.  By \cite[Theorem 4.1(2)]{DJ}, $N_G(B)=B$, and $N_G(Q)=B$, because $B$
normalizes $Q$ and, by \cite[Section 2.1 and Theorem 4.1(3)]{DJ},
$|N_G(Q)|=q^2(q-1)=|B|$.  By \cite[Section 2.2(7), Section 2.3.2 and
Theorem 4.1(6)]{DJ}, for every $A\in\mathcal T$ there is an element $c$ of
order two or four with $N_G(A)=A\langle c\rangle$ and
$A\cap\langle c\rangle=\{1\}$, and conjugation by each nonidentity power of
$c$ fixes no nonidentity element of $A$.
\item\label{it:str-maximal} By \cite[Proposition 3.4, Section 2.3.3,
Theorem 4.1(1)]{DJ}, every proper subgroup of $G$ is contained in a
conjugate of $B$, contained in some $N_G(A)$ with $A\in\mathcal T$, or is a
conjugate of $\Sz(2^d)$ for some proper divisor $d\ge3$ of $f$, and
$N_G(\Sz(2^d))=\Sz(2^d)$.
\end{enumerate}
\end{proposition}

Two consequences of \cref{prop:structure} are used repeatedly.
First, every element $z\ne1$ of odd order generates a cyclic subgroup of odd
order, which is contained in a maximal one, because $G$ is finite; hence $z$
is in a member of $\mathcal T$, and, by
\cref{prop:structure}\ref{it:str-meet}, every $z\ne1$ is in a conjugate of
$Q$ or in a member of $\mathcal T$.
Second, $A_0\in\mathcal T$: it is cyclic of odd order $q-1$, and if
$A_0\le A$ with $A$ cyclic, then $A$ is abelian, so
$A\le C_G(A_0)=A_0$ and $A=A_0$.  Since $\mathcal T$ is closed under
conjugation, every conjugate of $A_0$ is a torus as well, so two distinct
conjugates of $B$ meet in a member of $\mathcal T$.

The following subgroup condition is
\cite[assumption $(V3)_L$, preceding Proposition 33]{LSG}, with two levels
(the families $\mathcal H_1$ and $\mathcal H_2$ below), for the group $G$; as $G$ is nonabelian simple, it has trivial centre and is
almost simple, which is \cite[assumption $(V1)_L$]{LSG}.  For subgroups
$H,J\le G$, denote $H\preceq J$ if $[H:H\cap J]<L_0$, and denote
\[
\mathcal H_0\defeq\{\{1\}\},\quad
\mathcal H_1\defeq\{gQg^{-1}:g\in G\}\cup\mathcal T,\quad
\mathcal H_2\defeq\{gBg^{-1}:g\in G\}.
\]
For each proper divisor $d\ge3$ of $f$, let $\mathcal H'_d$ be the set of
conjugates of $\Sz(2^d)$.

\begin{lemma}\label{lem:subgroup-axioms}
The families just defined have the following properties.
\begin{enumerate}[label=(\roman*),ref=(\roman*)]
\item\label{it:ax-cover} They are closed under conjugation. There are at most
$L_0\log|G|$ families $\mathcal H'_d$.
Every proper subgroup $H$ satisfies $H\preceq J$ for some $J$ in
one of the listed families.
\item\label{it:ax-levels} For $i=1,2$, distinct $H,H'\in\mathcal H_i$ satisfy
$H\cap H'\preceq J$ for some $J\in\mathcal H_j$ with $j<i$.
Every $H\in\mathcal H_i$ satisfies $N_G(H)\preceq J$ for some
$J\in\mathcal H_1\cup\mathcal H_2$.
\item\label{it:ax-subfield} Distinct $H,H'\in\mathcal H'_d$ have
$H\cap H'\preceq J$ for some $J\in\mathcal H_1$.
Also $[N_G(H):H]\le L_0$ for $H\in\mathcal H'_d$.
\end{enumerate}
\end{lemma}
\begin{proof}
\Step{1. The first two assertions}
Conjugation preserves each definition.  The number of proper divisors of $f$
is at most $f=(\log q)/\log2$, and, by \cref{prop:suzuki}\ref{it:sz-simple},
$|G|>q^4$, so $f<\log|G|\le L_0\log|G|$.
A subgroup $H$ of a torus normalizer $N_G(A)$ has
$[H:H\cap A]\le[N_G(A):A]\le4<L_0$, that is, $H\preceq A\in\mathcal H_1$; in
all the other cases of \cref{prop:structure}\ref{it:str-maximal}, $H$ is
contained in a listed group.  This proves \ref{it:ax-cover}.
Distinct groups in $\mathcal H_1$ meet in $\{1\}\in\mathcal H_0$: for two
conjugates of $Q$ and for two tori this is
\cref{prop:structure}\ref{it:str-meet}, and a group of two-power order meets
a group of odd order trivially.  Two distinct groups in $\mathcal H_2$ meet in
a member of $\mathcal T$, as shown after \cref{prop:structure},
and $\mathcal T\subseteq\mathcal H_1$.
The normalizer assertions in \ref{it:ax-levels} follow from
\cref{prop:structure}\ref{it:str-normalizers}: the indices needed there are
one, two or four.

\Step{2. Centralizers of nonidentity elements}
We claim that the centralizer $C_G(z)$ of every $z\ne1$ is contained in a
member of $\mathcal H_1$.
Suppose first that $z$ is in a conjugate $Q'$ of $Q$, which is then the
only one, since distinct conjugates of $Q$ meet in $\{1\}$.
If $x$ centralizes $z$, then $xQ'x^{-1}$ is a conjugate of $Q$ containing
$xzx^{-1}=z$, hence equals $Q'$; thus $x$ normalizes $Q'$, and therefore $x$
is in the conjugate $B'=N_G(Q')$ of $B$.
If $z$ has order two, it belongs to $Z(Q')$.
Every element of $B'$ equals $ut$ for some $u\in Q'$ and some $t$ in the
corresponding conjugate of $A_0$. The element $u$ commutes with $z$.
If $ut$ also commutes with $z$, then $t$ does so, and, by the fixed-point
assertion of \cref{prop:structure}\ref{it:str-normalizers}, $t=1$.
Thus $C_G(z)\le Q'$.
If $z$ has order four, then $z^2$ is a nonidentity element of order
two and $C_G(z)\le C_G(z^2)\le Q'$.
If $z$ is instead in some $A\in\mathcal T$, this $A$ is unique, since
distinct members of $\mathcal T$ meet in $\{1\}$.  If $x$ centralizes $z$,
then $xAx^{-1}$ is a member of $\mathcal T$ containing $z$, hence equals $A$;
thus $C_G(z)\le N_G(A)=A\langle c\rangle$.
The group $A$ is abelian, and, by the fixed-point assertion for $c$,
$C_G(z)\le A$.  These cases prove the claim.

\Step{3. Two conjugate subfield groups}
Let $K_d=\Sz(2^d)$, and let $\sigma$ apply $\sigma_d$ to every matrix entry.
The elements of $G$ fixed by $\sigma$ are exactly $K_d$.
Indeed, $\sigma$ raises each parameter in \cref{def:suzuki} to its $2^d$-th
power, so the parameters of a fixed matrix are fixed, hence are in
$\F_{2^d}$; conversely, those parameter choices give fixed matrices.
On $\F_{2^d}$ the exponent $\theta$ agrees with the Suzuki exponent
$2^{(d+1)/2}$ of that subfield: writing $f=kd$ with $k$ odd, the difference
$(f+1)/2-(d+1)/2=d(k-1)/2$ of the powers of $2$ in $\theta$ and in
$2^{(d+1)/2}$ is a multiple of $d$, and
$z\mapsto z^{2^d}$ is the identity on $\F_{2^d}$.
Suppose $K_d\ne gK_dg^{-1}$ and $h\in K_d\cap gK_dg^{-1}$.
Then $h=gkg^{-1}$ for some $k\in K_d$.  As $\sigma$ is an automorphism of $G$
fixing $h$ and $k$,
\[
h=\sigma(h)=\sigma(g)k\sigma(g)^{-1},
\]
so $\sigma(g)g^{-1}$ commutes with $h$.
This element is not $1$: equality would give $g\in K_d$ and hence
$gK_dg^{-1}=K_d$.
The intersection is therefore contained in $C_G(\sigma(g)g^{-1})$, which, by
Step 2, is contained in a member of $\mathcal H_1$.
Conjugating this argument handles any two members of $\mathcal H'_d$.
The last normalizer assertion follows from
\cref{prop:structure}\ref{it:str-maximal}.
\end{proof}

Let $\varepsilon_0$ be from \cref{prop:suzuki}\ref{it:sz-growth}, let
$0<a<1$, and let $A\subseteq G$ generate $G$ with $|A|<|G|^{1-a}$.  Then
\begin{equation}\label{eq:single-growth}
|A^3|\ge |A|^{1+\min(a,\varepsilon_0)}.
\end{equation}
Indeed, by \cref{prop:suzuki}\ref{it:sz-growth}, either
$|A^3|\ge|A|^{1+\varepsilon_0}$, which gives \eqref{eq:single-growth} at once,
or $A^3=G$, and then
$|A|^{1+\min(a,\varepsilon_0)}\le|A|^{1+a}<|G|^{(1-a)(1+a)}
=|G|^{1-a^2}<|G|=|A^3|$.

\subsection{Three analytic inputs}
For a random variable $X$ on a finite set, denote by
$p_X(x)\defeq\Pp(X=x)$ its law.  The three entropies used here are
\begin{gather*}
\Ent(X)=-\sum_xp_X(x)\log p_X(x),\qquad
\Ent_2(X)=-\log\sum_xp_X(x)^2,\\
\Ent_\infty(X)=-\log\max_xp_X(x),
\end{gather*}
where $0\log0=0$.  As in \cite[Definition 35 and equation (31)]{LSG}, a
conditional entropy is the average of the entropies of the conditional laws:
\[
\Ent_2(X\mid Y)=\sum_{y:\Pp(Y=y)>0}\Pp(Y=y)
 \left[-\log\sum_x\Pp(X=x\mid Y=y)^2\right],
\]
and $\Ent(X\mid Y)$ is defined in the same way, with $\Ent$ in place of
$\Ent_2$.

\begin{proposition}[{\cite[Lemmas 36--37]{LSG}}]\label{prop:entropy}
Let $X,Y,X_1,\ldots,X_s$ be finite-valued random variables, and let $\phi$ be
a function.  Then
\[
\begin{gathered}
\Ent(X_1,\ldots,X_s)=\sum_{i=1}^s\Ent(X_i\mid X_1,\ldots,X_{i-1}),\qquad
\Ent(X\mid \phi(Y))\ge \Ent(X\mid Y),\\
\log|\supp p_X|\ge \Ent(X)\ge \Ent_2(X)\ge \Ent_\infty(X).
\end{gathered}
\]
If $X,Y$ are independent and group-valued, each of $\Ent,\Ent_2,\Ent_\infty$
of $XY$ is at least the corresponding entropy of either factor.
Multiplication by a fixed group element preserves all three entropies.
\end{proposition}

\begin{proposition}[{\cite[Lemma 34]{LSG}}]\label{prop:bsg}
There is an absolute $R\ge1$ with the following property.
Let $\nu,\xi$ be probability measures on a finite group $K$, and let
$\Lambda>2$.  If
\[
\norm{\nu*\xi}_2>\Lambda^{-1}\norm\nu_2^{1/2}\norm\xi_2^{1/2},
\]
then there is a nonempty symmetric $A\subseteq K$ such that
\[
\Lambda^{-R}\norm\nu_2^{-2}\le |A|\le \Lambda^R\norm\nu_2^{-2},\quad
|A^3|\le \Lambda^R|A|,\quad
(\widetilde\nu*\nu)(a)\ge \Lambda^{-R}|A|^{-1}\quad\text{for every }a\in A.
\]
\end{proposition}

\begin{proposition}[{\cite[Proposition 41]{LSG}}]
\label{prop:interlace}
Take $q$ large enough for \eqref{eq:dim-bound}.
Fix $a'>0$ and $\beta>0$.
Let $X_1,\ldots,X_8$ be independent $G$-valued random variables with
$\Ent_\infty(X_i)\ge a'\log|G|$.
Let $Y_1,\ldots,Y_7$ be independent $G$-valued random variables with a
common law,
independent of all the $X_i$. Suppose that
\[
\Pp(Y_1\in gH)\le [G:H]^{-\beta}\qquad\text{for all }g\in G\text{ and }H<G.
\]
For a fixed tuple $y=(y_1,\ldots,y_7)$, denote
$Z_y\defeq X_1y_1X_2y_2\cdots y_7X_8$ and
\[
\beta'\defeq8^{-3}\min\bigl(\beta/(5L_0),a'/2\bigr).
\]
If $q$ exceeds a bound depending only on $a',\beta,L_0$, then,
except for a set of $y$ of probability at most $|G|^{-\beta/(4L_0)}$,
\[
\Pp(Z_y\in gH)\le [G:H]^{-\beta'/2}
\qquad\text{for all }g\in G\text{ and }H<G.
\]
\end{proposition}
The hypotheses of \cite[Proposition 41]{LSG} on the group are the bound
\eqref{eq:dim-bound} on the dimensions of the nontrivial irreducible
representations of $G$, the triviality of the centre of $G$, and the
subgroup condition of \cref{lem:subgroup-axioms}.  The hypothesis of
\cite[Proposition 41]{LSG} on the law of the $Y_i$ is that, for some
$0<\alpha\le\beta/4$, the coset bound $[G:H]^{-\beta}$ holds for every $H<G$
with $|H|\ge|G|^\alpha$ and for every $H$ in $\mathcal H_1\cup\mathcal H_2$.  Our coset bound holds for every proper
subgroup, so any $\alpha$ in that range serves; take $\alpha=\beta/8$.  In
\cite[Proposition 41]{LSG}, with the two levels of
\cref{lem:subgroup-axioms}, there are $2^{2+1}=8$ variables $X_i$, and the
exponent contains the factor $8^{-3}$.

\subsection{An entropy gain proportional to the initial entropy}
The next lemma and its proof follow \cite[Lemma 39 and Proposition 42]{LSG};
we give the proof because we need $\gamma$ independent of $a$.

\begin{lemma}\label{lem:weighted}
Fix $\beta>0$ and denote $b_0\defeq1/(3L_0)$. There is $\gamma>0$, depending
only on $\beta,L_0,\varepsilon_0$, with the following property.
Fix $h>0$. Let $q$ be sufficiently large in terms of these constants
and $h$. Let $D=|G|^a$ be an integer, where $h\le a\le1-b_0$.
Let $X_1,\ldots,X_9$ be independent and uniform on sets of size $D$ in $G$.
Let $Y_1,\ldots,Y_7$ be independent $G$-valued random variables with a
common law, independent of all nine $X_i$, and suppose that
$\Pp(Y_1\in gH)\le[G:H]^{-\beta}$ for all $g\in G$ and $H<G$.  Then
\[
\Ent_2(X_1Y_1X_2Y_2\cdots Y_7X_8X_9\mid Y_1,\ldots,Y_7)
 \ge (1+\gamma)\log D.
\]
\end{lemma}
\begin{proof}
\Step{1. Choose constants before $h$}
Let $R$ be from \cref{prop:bsg}, and denote
\[
k\defeq\frac{1}{2\cdot8^3}\min\left(\frac{\beta}{5L_0},\frac14\right),
\quad
\Delta\defeq\min(b_0/4,\varepsilon_0),\quad
\gamma\defeq\min\left(\frac1{4R},\frac{b_0}{8R},
                 \frac{k}{2RL_0},\frac{\Delta}{4R}\right).
\]

\Step{2. Obtain coset bounds}
Let $a'$ be the largest member of $\{h2^j:j\ge0\}$ that is at most $a$.  It
exists because $h\le a$, and $a'>a/2$, since otherwise $2a'$ would be a larger
member of that set still at most $a$.  Also $a'\le a\le1$.
Each $X_i$ has $\Ent_\infty(X_i)=a\log|G|\ge a'\log|G|$.
Once $h$ is fixed there are only finitely many possible values of $a'$, so one
lower bound on $q$ suffices in \cref{prop:interlace} for every allowed $a$.
Its $\beta'$ satisfies $\beta'/2\ge ka$: indeed $a\le1$ gives
$\beta/(5L_0)\ge a\beta/(5L_0)$, and $a'>a/2$ gives $a'/2>a/4$, so
\[
\frac{\beta'}2
 =\frac1{2\cdot8^3}\min\left(\frac{\beta}{5L_0},\frac{a'}2\right)
 \ge\frac{a}{2\cdot8^3}\min\left(\frac{\beta}{5L_0},\frac14\right)
 =ka.
\]
Call $y$ good when the conclusion of \cref{prop:interlace} holds for $y$.
For good $y$, the law $\nu$ of $Z_y$ satisfies
$\nu(gH)\le[G:H]^{-ka}$ for all $g\in G$ and $H<G$.

\Step{3. Gain entropy for a good tuple}
Let $\xi$ be the law of $X_9$ and denote $t\defeq\Ent_2(Z_y)$.
By \cref{prop:entropy}, $t\ge a\log|G|$.
If $t>(1-b_0/2)\log|G|$, then
\[
\Ent_2(Z_yX_9)\ge t
 >a\log|G|+(b_0/2)\log|G|
 \ge a\log|G|+2\gamma a\log|G|,
\]
where the middle inequality uses $a\le1-b_0$, and the last one uses $a\le1$
and $2\gamma\le b_0/2$.

Assume instead that $t\le(1-b_0/2)\log|G|$.
Suppose, for a contradiction, that
\[
\Ent_2(Z_yX_9)<\frac{t+a\log|G|}{2}+2\gamma a\log|G|.
\]
Every finite-valued $U$ has $\Ent_2(U)=-2\log\norm{p_U}_2$, and here
$\Ent_2(X_9)=\log D=a\log|G|$, so this inequality reads
\[
-2\log\norm{\nu*\xi}_2
 <\frac{-2\log\norm\nu_2-2\log\norm\xi_2}{2}+2\gamma a\log|G|,
\]
that is,
\[
\norm{\nu*\xi}_2>
 |G|^{-\gamma a}\norm\nu_2^{1/2}\norm\xi_2^{1/2}.
\]
For large $q$ we have $|G|^{\gamma a}\ge |G|^{\gamma h}>2$, so we may apply
\cref{prop:bsg} with $\Lambda=|G|^{\gamma a}$.
The resulting symmetric set $A$ satisfies
\[
|G|^{a/2}\le |A|<|G|^{1-b_0/4},\quad
|A^3|\le |G|^{R\gamma a}|A|,\quad
(\widetilde\nu*\nu)(A)\ge |G|^{-R\gamma a}.
\]
For the lower size bound, use $t\ge a\log|G|$ and $R\gamma\le1/4$.
For the upper size bound, use
$t\le(1-b_0/2)\log|G|$ and $R\gamma a\le b_0/8<b_0/4$.
The third bound is the pointwise bound of \cref{prop:bsg}, summed over $A$.

Let $H=\langle A\rangle$.
If $H<G$, then, for independent $Z,Z'$ with law $\nu$, by
\eqref{eq:minimum-index},
\[
(\widetilde\nu*\nu)(H)
 =\Pp(Z^{-1}Z'\in H)
 =\sum_{gH\in G/H}\nu(gH)^2
 \le\max_{gH}\nu(gH)
 \le |G|^{-ka/L_0},
\]
which contradicts $A\subseteq H$ and $R\gamma<k/L_0$.
Thus $A$ generates $G$.  By \eqref{eq:single-growth} with $b_0/4$ in place
of $a$, as $|A|<|G|^{1-b_0/4}$,
\[
\frac{|A^3|}{|A|}\ge |A|^\Delta
 \ge |G|^{\Delta a/2}>|G|^{R\gamma a},
\]
again a contradiction.
Hence the assumed strict inequality fails, and, as $t\ge a\log|G|$,
\[
\Ent_2(Z_yX_9)\ge\frac{t+a\log|G|}{2}+2\gamma a\log|G|
 \ge a\log|G|+2\gamma a\log|G|.
\]

\Step{4. Average}
For every tuple $y$, good or bad, by \cref{prop:entropy},
$\Ent_2(Z_yX_9)\ge a\log|G|$.  For large $q$, the probability $p$ of a bad
tuple, which is at most $|G|^{-\beta/(4L_0)}$, is at most $1/2$, so
\[
\Ent_2(X_1Y_1\cdots Y_7X_8X_9\mid Y_1,\ldots,Y_7)
 \ge(1-p)(1+2\gamma)a\log|G|+p\,a\log|G|
 \ge(1+\gamma)\log D.
\qedhere
\]
\end{proof}

\subsection{Regular sets and auxiliary variables}
For $z=(z_1,\ldots,z_s)$, a prefix of length $i$ is
$(z_1,\ldots,z_i)$; the prefix of length zero is empty.
Following \cite[Definition 44]{LSG}, a nonempty $A\subseteq G^s$ is
\textbf{\boldmath regular with degrees $D_1,\ldots,D_s$} if every prefix of length $i-1$
occurring in $A$ has exactly $D_i$ possible next coordinates in $A$.

\begin{lemma}[{\cite[Section 4.3, the passage after Lemma 45]{LSG}; see also
\cite[Section 3.2, equation (13)]{Varju}}]\label{lem:regular}
Fix $h>0$.  For all sufficiently large $|G|$, in terms of $h$ only, every
$s\ge1$ and every nonempty $S\subseteq G^s$ satisfy the following: $S$
contains a regular subset $A$ such that
\[
|A|\ge |S||G|^{-2hs},\qquad
D_i=1\ \text{or}\ D_i\ge |G|^h\quad\text{for }1\le i\le s.
\]
Moreover, $|A|=\prod_iD_i$, since exactly $\prod_{j>i}D_j$ elements of $A$
have a given occurring prefix of length $i$; and if $X$ is uniform on $A$, then,
conditional on any occurring prefix of length $i-1$, its next coordinate is
uniform on a set of size $D_i$.
\end{lemma}

\begin{proposition}[{\cite[Lemma 55]{LSG}, after \cite[Lemma 17]{Varju}}]
\label{prop:auxiliary}
Take $q$ large enough for \eqref{eq:dim-bound}.
Let $s\ge1$, denote $K\defeq G^s$ and $N\defeq|G|^s$, and take
$0<\varepsilon_1<1$ and $0<\delta<\varepsilon_1/(8L_0)$.
Let $S\subseteq K$ be nonempty and satisfy
\[
u_S(xH)\le [K:H]^{-\varepsilon_1}N^\delta
\qquad\text{for all }x\in K\text{ and }H<K.
\]
There are a nonempty subset $S_1\subseteq S$ and a set
$J\subseteq[s]$ with the following properties.
Denote $\beta\defeq\varepsilon_1/(2L_0)$ and let $Y$ be uniform on $S_1$.
For $i\in J$,
\[
\Pp(Y_i\in gH)\le[G:H]^{-\beta}\qquad\text{for all }g\in G\text{ and }H<G.
\]
Moreover,
$|G|^{|[s]\setminus J|}\le N^{\delta/\beta}$.
\end{proposition}

\subsection{Growth from coordinates with large degrees}
The next proposition is \cite[Proposition 51]{LSG} for $G^s$.

\begin{proposition}\label{lem:large}
Let $0<\varepsilon_1<1$.  There are $\kappa>0$ and $\delta_0>0$, depending
only on $\varepsilon_1$ and $L_0$, with the following property.  Let $q$ be
large enough for \eqref{eq:dim-bound} and \eqref{eq:minimum-index}, let
$s\ge1$, denote $K\defeq G^s$ and $N\defeq|G|^s$, and assume that $0<\delta<\delta_0$ and
$|G|\ge 2^{2/\varepsilon_1}$.
Let $S\subseteq K$ be nonempty and symmetric, with
$u_S(xH)\le[K:H]^{-\varepsilon_1}N^\delta$ for all $x\in K$ and $H<K$, and let
$A\subseteq S$ be regular with degrees $D_i$.  Denote
$I_{\rm large}\defeq\{i:D_i>|G|^{1-1/(3L_0)}\}$ and $I_{\rm small}\defeq[s]\setminus I_{\rm large}$.
Then either $|S^3|>N^{1-\varepsilon_1+\delta}$ or
\[
|S^{14}|\ge N^\kappa |G|^{|I_{\rm large}|}.
\]
\end{proposition}
In \cite{LSG}, a finite group $K$ is $L^{-1}$-quasi-random if
$\dim\pi>|K|^{1/L}$ for every nontrivial irreducible representation $\pi$ of
$K$; for $G=\Sz(q)$ and $L=L_0$ this is \eqref{eq:dim-bound}.
\Cref{lem:large} is proved there for a direct product of pairwise
nonisomorphic finite simple groups, which $G^s$ is not when $s\ge2$.  Its
proof uses this hypothesis only in \cite[Lemma 43]{LSG}, to obtain
\cite[inequality (43)]{LSG}, which \cite[proof of Lemma 49]{LSG} uses only
in the form $2^{|I_{\rm small}|}\le|G|^{\varepsilon_1|I_{\rm small}|/2}$.  Under
our hypothesis $|G|\ge2^{2/\varepsilon_1}$ we have $2\le|G|^{\varepsilon_1/2}$,
and hence that inequality, so the proof applies verbatim to $G^s$.  Its two
constants are implicit there, and named here.

\subsection{The growth theorem}
We need one more set inequality, due to Helfgott.
\begin{proposition}[{\cite[proof of Lemma 2.2]{Helfgott}, quoted as
\cite[equation (14)]{Varju}}]
\label{prop:tripling}
Let $S$ be a nonempty finite symmetric subset of a group.
For every integer $k\ge3$,
\[
\frac{|S^k|}{|S|}
 \le\left(\frac{|S^3|}{|S|}\right)^{k-2}.
\]
\end{proposition}

\begin{theorem}\label{thm:product}
For each $0<\varepsilon_1<1$, there are $\delta>0$ and $q_0$ depending
only on $\varepsilon_1$ such that the following holds.
Let $q\ge q_0$, let $s\ge1$, and denote $K\defeq\Sz(q)^s$ and $N\defeq|K|$.
Let $S\subseteq K$ be nonempty and symmetric. Suppose that
\[
|S|<N^{1-\varepsilon_1},\qquad
u_S(xH)\le[K:H]^{-\varepsilon_1}N^\delta
\quad\text{for all }x\in K\text{ and }H<K.
\]
Then $|S^3|\ge|S|^{1+\delta}$.
\end{theorem}
\begin{proof}
\Step{1. Fix the constants in order}
Denote $\beta\defeq\varepsilon_1/(2L_0)$, and take $\kappa$ and $\delta_0$ from
\cref{lem:large} and $\gamma$ from \cref{lem:weighted} for this $\beta$.
Choose
\[
0<h<\min\left(1,\frac{\gamma\kappa}{8(1+\gamma)}\right).
\]
Choose $\delta>0$ so that
\[
\delta<
\min\left(\delta_0,\frac{\varepsilon_1}{8L_0},
 \frac{\beta\kappa}{4},
 \frac{\gamma\kappa}{28(1+\gamma)}\right).
\]
All choices depend only on $\varepsilon_1$ and absolute constants.
Take $q_0$ so large that \cref{lem:regular} (for this $h$),
\cref{lem:weighted} (for this $\beta$ and $h$), \cref{prop:auxiliary} and
\cref{lem:large} apply; none of these thresholds depends on $s$.
Denote $G\defeq\Sz(q)$, so that $N=|G|^s$.
By \cref{lem:regular}, there is a regular $A\subseteq S$ with
$|A|\ge|S|N^{-2h}$, with degrees $D_i$.
Take $S_1\subseteq S$ and $J\subseteq[s]$ from \cref{prop:auxiliary}, and
denote $I_{\rm large}\defeq\{i:D_i>|G|^{1-1/(3L_0)}\}$ and
$I_{\rm small}\defeq[s]\setminus I_{\rm large}$, as in \cref{lem:large}.

\Step{2. The case $|S^3|>N^{1-\varepsilon_1+\delta}$}
If $|S^3|>N^{1-\varepsilon_1+\delta}$, then
\[
|S|^{1+\delta}
 <N^{(1-\varepsilon_1)(1+\delta)}
 =N^{1-\varepsilon_1+\delta-\varepsilon_1\delta}
 \le N^{1-\varepsilon_1+\delta}<|S^3|.
\]
Otherwise, by \cref{lem:large}, and as $D_i\le|G|$,
\begin{equation}\label{eq:large-bound}
\log|S^{14}|\ge \kappa\log N+
 \sum_{i\in I_{\rm large}}\log D_i.
\end{equation}

\Step{3. Sum the weighted entropy gain}
Choose $X_1,\ldots,X_9$ uniform on $A$ and $Y_1,\ldots,Y_7$ uniform on
$S_1$, with all sixteen variables independent.
For a fixed tuple $y=(y_1,\ldots,y_7)\in S_1^7$, denote
$Z_y\defeq X_1y_1X_2y_2\cdots y_7X_8X_9$, a random element of $S^{16}$.
Denote by $Z_y^{(i)}$ its coordinate $i$, and by $P_i$ the tuple of the nine
prefixes of length $i-1$ of the $X_j$.  The first $i-1$ coordinates of $Z_y$
are a function of $P_i$, so, by the chain rule, the conditioning
inequality, and $\Ent\ge\Ent_2$ applied to each conditional law, all from
\cref{prop:entropy},
\[
\Ent(Z_y)
 =\sum_{i=1}^s \Ent(Z_y^{(i)}\mid Z_y^{(1)},\ldots,Z_y^{(i-1)})
 \ge\sum_{i=1}^s \Ent(Z_y^{(i)}\mid P_i)
 \ge\sum_{i=1}^s \Ent_2(Z_y^{(i)}\mid P_i).
\]
Conditional on a fixed occurring value of $P_i$, the nine next
coordinates are independent, and each is uniform on a set of
size $D_i$, by \cref{lem:regular}.
The independence holds because the nine variables $X_j$ are independent
and each prefix condition concerns only one of them.  Conditioning on $P_i$
does not change the joint law of the $Y_j$, which stay independent of the
$X_j$.

For $i\in I_{\rm small}\cap J$ with $D_i>1$, denote
$a_i\defeq(\log D_i)/\log|G|$.  Denote by $\Ee_y$ the average over $y$
with the law of $(Y_1,\ldots,Y_7)$, and by $\Ent_2(\,\cdot\mid P_i=\vec p)$
the $\Ent_2$ of the conditional law given $P_i=\vec p$.
Then $h\le a_i$ by \cref{lem:regular}, and $a_i\le1-1/(3L_0)$ as
$i\in I_{\rm small}$.  For each fixed occurring prefix tuple $\vec p$,
the nine next coordinates are independent and uniform on sets of size
$D_i=|G|^{a_i}$, and, as $i\in J$, the $Y_j^{(i)}$ satisfy the coset bound of
\cref{prop:auxiliary}, so, by \cref{lem:weighted} with $a=a_i$,
\[
\Ee_y \Ent_2(Z_y^{(i)}\mid P_i=\vec p)\ge(1+\gamma)\log D_i.
\]
Hence, by the definition of conditional entropy,
\[
\Ee_y \Ent_2(Z_y^{(i)}\mid P_i)
 =\sum_{\vec p}\Pp(P_i=\vec p)\,\Ee_y \Ent_2(Z_y^{(i)}\mid P_i=\vec p)
 \ge(1+\gamma)\log D_i.
\]
For $D_i=1$, this lower bound is $0$, and it holds as entropy is
nonnegative.  For every other coordinate $i$, by \cref{prop:entropy},
$\Ent_2(Z_y^{(i)}\mid P_i)\ge\log D_i$ for each fixed tuple $y$.  Summing
these bounds over $i$,
\[
\begin{split}
\log|S^{16}|&\ge \Ee_y \Ent(Z_y)\\
&\ge \sum_i\log D_i+\gamma\sum_{i\in I_{\rm small}\cap J}\log D_i\\
&\ge \log|S|+\gamma\sum_{i\in I_{\rm small}}\log D_i
 -(2h+\gamma\delta/\beta)\log N.
\end{split}
\tag{*}\label{eq:entropy-sum}
\]
For the last line we used $\sum_i\log D_i=\log|A|\ge\log|S|-2h\log N$ and,
by \cref{prop:auxiliary},
\[
\sum_{i\notin J}\log D_i\le |[s]\setminus J|\log|G|
 \le(\delta/\beta)\log N.
\]

\Step{4. Combine the two bounds}
Adding $\gamma$ times \eqref{eq:large-bound} to \eqref{eq:entropy-sum}, and
using $|S^{14}|\le|S^{16}|$,
\[
(1+\gamma)\log|S^{16}|
 \ge\log|S|+\gamma\Bigl(\sum_{i\in I_{\rm large}}\log D_i
   +\sum_{i\in I_{\rm small}}\log D_i\Bigr)
 +\gamma\kappa\log N-\Bigl(2h+\frac{\gamma\delta}{\beta}\Bigr)\log N,
\]
in which the two sums over coordinates add up to
$\sum_{i=1}^s\log D_i=\log|A|$.
Using $\log|A|\ge\log|S|-2h\log N$ a second time,
\[
(1+\gamma)\log|S^{16}|
 \ge(1+\gamma)\log|S|
 +\left(\gamma\kappa-2h(1+\gamma)-\frac{\gamma\delta}{\beta}\right)
       \log N.
\]
By the choices of $h$ and $\delta$ in Step 1,
$2h(1+\gamma)\le\gamma\kappa/4$ and
$\gamma\delta/\beta\le\gamma\kappa/4$, so the parenthesis is at least
$\gamma\kappa/2$.  By \cref{prop:tripling} with $k=16$,
\[
14\log\frac{|S^3|}{|S|}
 \ge\log\frac{|S^{16}|}{|S|}
 \ge\frac{\gamma\kappa}{2(1+\gamma)}\log N
 \ge\frac{\gamma\kappa}{2(1+\gamma)}\log|S|.
\]
As $\delta\le\gamma\kappa/[28(1+\gamma)]$, it follows that
$|S^3|\ge|S|^{1+\delta}$.
\end{proof}

\section{From escape to a spectral gap}\label{sec:spectral}
In this section we apply the method of Bourgain and Gamburd~\cite{BG}: we
bound the $\ell^2$ norms of convolution powers of the projections $\mu_I$
of $\mu$ (\cref{lem:flatten}; see \cite[Theorem 3 and Section 3.1]{Varju}),
and deduce a spectral gap by bounding a trace, as in
\cite[Section 5, p.~303]{Varju}.

\begin{lemma}\label{lem:flatten}
Let $\eta$ be from \cref{prop:escape}.
There are absolute $j_0\ge1$ and $q_1$ with the following property.
Let $q\ge q_1$, $s\ge1$, $K\defeq\Sz(q)^s$, and $N\defeq|K|$.
Let $\nu$ be a symmetric probability measure on $K$ such that
\[
\norm\nu_2^2\le N^{-\eta},\qquad
\nu(xH)\le[K:H]^{-\eta/2}\quad\text{for all }x\in K\text{ and }H<K.
\]
Then $\norm{\nu^{(2^{j_0})}}_2^2\le N^{-7/8}$.
\end{lemma}
\begin{proof}
\Step{1. A bound on $\norm{\xi*\xi}_2$}
Denote $\alpha\defeq\min(\eta/4,1/32)$, and take $\delta>0$ from
\cref{thm:product} for $\varepsilon_1=\alpha$.
Let $R$ be from \cref{prop:bsg}.
Choose a positive absolute $\zeta$ with
$R\zeta<\min(\eta/2,1/16,\delta/2,\delta\eta/2)$.
Take $q_1$ large enough that $|\Sz(q)|^\zeta>2$ for every $q\ge q_1$,
and that \cref{thm:product} applies.

Let $\xi$ be a convolution power of $\nu$ and suppose
\[
N^{-7/8}<\norm\xi_2^2\le N^{-\eta}.
\]
We claim that $\norm{\xi*\xi}_2\le N^{-\zeta}\norm\xi_2$.
If not, apply \cref{prop:bsg} with both measures equal to $\xi$
and $\Lambda=N^\zeta$.
The measure $\xi$ is symmetric, and, by \cref{lem:cosets}, every convolution
power $\nu^{(n)}$ with $n\ge1$ satisfies the coset bound of $\nu$.
Denote by $\tau$ the number with $\norm\xi_2^{-2}=N^\tau$; then
$\eta\le\tau<7/8$.  The resulting symmetric set $A$ satisfies
\[
N^{\tau-R\zeta}\le|A|\le N^{\tau+R\zeta},\qquad
|A^3|\le N^{R\zeta}|A|.
\]
For all $x\in K$ and $H<K$, as $\widetilde\xi=\xi$, by the pointwise bound of
\cref{prop:bsg} and by the coset bound of $\xi*\xi$,
\[
N^{-R\zeta}u_A(xH)=N^{-R\zeta}\frac{|A\cap xH|}{|A|}
 \le\sum_{z\in A\cap xH}(\xi*\xi)(z)
 \le(\xi*\xi)(xH)\le[K:H]^{-\eta/2}.
\]
As $R\zeta<\delta$ and $\alpha<\eta/2$, it follows that
$u_A(xH)\le N^{R\zeta}[K:H]^{-\eta/2}\le N^\delta[K:H]^{-\alpha}$.
As $\eta\le\tau<7/8$, $R\zeta<\min(\eta/2,1/16)$ and $\alpha\le1/32$,
\[
|A|\ge N^{\tau-R\zeta}>N^{\eta/2},\qquad
|A|\le N^{\tau+R\zeta}<N^{7/8+1/16}=N^{15/16}<N^{1-\alpha}.
\]
Hence, by \cref{thm:product},
\[
N^{R\zeta}\ge\frac{|A^3|}{|A|}
 \ge |A|^\delta\ge N^{\delta\eta/2},
\]
which contradicts $R\zeta<\delta\eta/2$ and proves the claim.

\Step{2. Iterate}
Choose an integer $j_0\ge1$ with $2j_0\zeta\ge7/8$, and denote
$\xi_j\defeq\nu^{(2^j)}$ for $0\le j\le j_0$.  By \cref{lem:cosets},
$\norm{\xi_{j+1}}_2\le\norm{\xi_j}_2$ for $j<j_0$, so, if
$\norm{\xi_j}_2^2\le N^{-7/8}$ for some $j<j_0$, then
$\norm{\xi_{j_0}}_2^2\le N^{-7/8}$.  Otherwise, every $\xi_j$ with $j<j_0$
satisfies $N^{-7/8}<\norm{\xi_j}_2^2\le\norm\nu_2^2\le N^{-\eta}$, so, by
Step 1, $\norm{\xi_{j+1}}_2^2=\norm{\xi_j*\xi_j}_2^2
\le N^{-2\zeta}\norm{\xi_j}_2^2$.  Hence, as $2j_0\zeta\ge7/8$,
\[
\norm{\xi_{j_0}}_2^2\le N^{-2j_0\zeta}\norm\nu_2^2
 \le N^{-7/8-\eta}<N^{-7/8}.
\qedhere
\]
\end{proof}

\begin{proof}[Proof of \cref{thm:main}]
Work on the event that the three parts of \cref{lem:simultaneous} hold,
whose probability is at least $1-C_7q^{-1/10}$; take $C_1=C_7$, and take
$q_*$ larger than every absolute threshold used below.

\Step{1. Apply \cref{lem:flatten} to every nonempty set of coordinates}
Let $I\subseteq[m]$ be nonempty, let $s\defeq|I|$, and denote
$K\defeq G^I$, $N\defeq|G|^s$ and $\nu\defeq\mu_I^{(n_s)}$.
By \cref{prop:escape}, $\nu(xH)\le[K:H]^{-\eta/2}$ for all $x\in K$ and
$H<K$.  As $\nu$ is symmetric and $n_s$ is even, by \cref{lem:cosets}
with $n=n_s$, $n'=n_s/2$ and $H=\{1\}$, and by \cref{prop:escape} with
$H=\{1\}$,
\[
\norm\nu_2^2=(\nu*\nu)(1)
 =\mu_I^{(2n_s)}(1)
 \le\mu_I^{(n_s)}(1)\le[G^I:\{1\}]^{-\eta}=N^{-\eta}.
\]
Denote $T\defeq2^{j_0}n_s$, so that $\nu^{(2^{j_0})}=\mu_I^{(T)}$.  By
\cref{lem:flatten},
\begin{equation}\label{eq:walk-norm}
\norm{\mu_I^{(T)}}_2^2\le N^{-7/8}.
\end{equation}
Moreover, $T\le C_T\log N$, where $C_T\defeq21\cdot2^{j_0}/4$ is absolute.
Indeed, by \cref{prop:suzuki}\ref{it:sz-simple}, $|G|>q^4$, so
$\log N=s\log|G|\ge4s\log q$, and, by \cref{lem:simultaneous},
$n_s\le21s\log q\le(21/4)\log N$.

\Step{2. Bound the eigenvalues on representations nontrivial at every coordinate of $I$}
For all sufficiently large $q$ we have
$c_{\rm rep}q^{3/2}\ge q^{5/4}>|G|^{1/4}$.
Let $\pi\colon K\to\GL(V)$ be an irreducible unitary representation that is
the tensor product of nontrivial irreducible representations $\pi_i$ of the
factors, for $i\in I$.  By \cref{prop:suzuki}\ref{it:sz-dim},
\[
\dim\pi=\prod_{i\in I}\dim\pi_i\ge |G|^{s/4}=N^{1/4}.
\]
Denote by $\pi(\mu_I)\defeq\sum_{g\in K}\mu_I(g)\pi(g)$ the image of $\mu_I$
in $\pi$, and similarly for other representations and measures.  The
operator $\pi(\mu_I)$ is self-adjoint, because $\pi(g)^*=\pi(g^{-1})$ and $\mu_I$ is symmetric; let
$\lambda$ be any of its eigenvalues.

For $k\ge1$, the measure $\mu_I^{(k)}$ is symmetric, and, for $v\in\ell^2(K)$
and $x\in K$,
\[
M_{\mu_I}M_{\mu_I^{(k)}}v(x)
 =\sum_{g,h}\mu_I(g)\mu_I^{(k)}(h)v((gh)^{-1}x)
 =M_{\mu_I^{(k+1)}}v(x),
\]
so $M_{\mu_I}^{\,2T}=M_{\mu_I^{(2T)}}$.  The operator $M_{\mu_I}$ on
$\ell^2(K)$ is the image of $\mu_I$ in the regular representation of $K$,
which contains $\dim\pi$ copies of the irreducible representation $\pi$, so
$\lambda$ is an eigenvalue of $M_{\mu_I}$ of multiplicity at least $\dim\pi$.
Like $\pi(\mu_I)$, the operator $M_{\mu_I}$ is self-adjoint, so its eigenvalues are real, and their $2T$-th powers are
nonnegative.  Hence $\dim\pi\cdot|\lambda|^{2T}\le\Tr(M_{\mu_I}^{\,2T})$.  In the basis
$\{\one_{\{x\}}:x\in K\}$, each diagonal entry of $M_{\mu_I}^{\,2T}$ is $\mu_I^{(2T)}(1)$, so, by
\cref{lem:cosets} and \eqref{eq:walk-norm},
\[
\Tr(M_{\mu_I}^{\,2T})
 =N\mu_I^{(2T)}(1)
 =N\norm{\mu_I^{(T)}}_2^2\le N^{1/8}.
\]
Therefore $|\lambda|^{2T}\le N^{1/8}/\dim\pi\le N^{-1/8}$, and
\[
|\lambda|\le\exp\left(-\frac{\log N}{16T}\right)
 \le\exp\left(-\frac1{16C_T}\right).
\]

\Step{3. Treat every nontrivial representation}
Every irreducible representation of $G^m$ is a tensor product of irreducible
representations of the $m$ factors.  If it is nontrivial, the set $I$ of
coordinates at which its factor is nontrivial is nonempty, and the factors
at the other coordinates are trivial, so the image of $\mu$ in it equals the
image of $\mu_I$ in the tensor product of its factors at the coordinates in
$I$.  Fix a decomposition of $\ell^2(G^m)$ into pairwise orthogonal
irreducible subrepresentations.  Hence, by Step 2, every eigenvalue of $M_\mu$
on every nontrivial summand of this decomposition has absolute value at most $\exp(-1/(16C_T))$.  The constant functions form the only
trivial summand, so $\ell^2_0(G^m)$ is the orthogonal sum of the nontrivial
summands, and $M_\mu$ preserves each of them.  As $M_\mu$ is self-adjoint, it
follows that $\opnorm{M_\mu|_{\ell^2_0(G^m)}}\le\exp(-1/(16C_T))$.  Take
$\varepsilon=1-\exp(-1/(16C_T))>0$.

\Step{4. Check the generating set}
By \cref{prop:escape} with $I=[m]$, the elements $a$ and $b$ generate $G^m$.
We may take $q_*$ so large that $g_1\ge2$.  By
\cref{lem:simultaneous}\ref{it:sim-relations}, applied to one coordinate,
none of the words $x^2$, $y^2$, $xy$ and $xy^{-1}$, which are nontrivial of
length two, equals $1$ at $(a,b)$.  Each equality between two of
$a,a^{-1},b,b^{-1}$ is equivalent to one of these four relations, so the four elements
are distinct.  The multiset $\{a,a^{-1},b,b^{-1}\}$ is therefore a symmetric
set $S$ of four elements with $u_S=\mu$.
\end{proof}

\end{document}